\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,graphicx,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks,pdftitle={Quasi-periodic structures in prime gaps},
  pdfauthor={A. M. Silva},
  pdfsubject={Rational frequencies in sums of consecutive gaps between primes and prime constellations}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\M}{M_{X,H}}
\newcommand{\HH}{\mathcal H}
\newcommand{\UU}{U_{\HH}(q)}
\newcommand{\ct}{\mathfrak S}
\newcommand{\av}{\operatorname{av}}
\newcommand{\B}{B_{\HH}}
\newcommand{\R}{R_{\HH}}
\newcommand{\real}{\operatorname{Re}}
\title{Quasi-periodic structures in prime gaps}
\author{A. M. Silva}
\date{}
\begin{document}
\maketitle
\vspace{-2.7em}
\begin{abstract}
Among the primes in $(X,2X]$, how often is a sum of consecutive gaps divisible by six? Choose the number $r$ of gaps uniformly from $1$ to $H$ and then choose the sum uniformly among the sums of length $r$. If the interval contains $N$ primes, the probability tends to $1/2$ for $X^{1/6+\varepsilon}\le H\le(1-c)N$ with $\varepsilon,c>0$ fixed. More generally, near a reduced fraction $a/q$ the Fourier transform of the sum agrees with its profile near zero multiplied by $\mu(q)^2/\varphi(q)^2$. The error is smaller than any fixed negative power of $\log X$, uniformly for $q$ up to any fixed power of $\log X$. For $X^{1/3+\varepsilon}\le H\le(1-c)N$, every value above such a threshold in modulus lies near a rational with squarefree denominator. For gaps between successive starts of a prime constellation, estimates for the number of starts and the number of pairs of starts imply a limiting profile at each fixed frequency for every $H\to\infty$ with $H<N$.
\end{abstract}


\section{Introduction}\label{sec:intro}

Every prime greater than three is congruent to $1$ or $5$ modulo six. A sum of consecutive gaps is therefore divisible by six precisely when its two endpoint primes belong to the same class. For instance, the primes $7,11,13,17$ give the gaps $4,2,4$, and both sums of two consecutive gaps are divisible by six. Permuting the gaps to $4,4,2$ leaves their individual frequencies unchanged but replaces one of the sums by eight.

Two distinct primes chosen uniformly in $(X,2X]$ agree modulo six with probability tending to $1/2$, by the prime number theorem in arithmetic progressions. Does the same limit hold if the second prime must be one of the next $H$ primes after the first? When $H$ grows more slowly than the number of primes this restriction excludes almost all pairs.

Let $p_1<\cdots<p_N$ be the primes in $(X,2X]$. Put $g_n=p_{n+1}-p_n$ and
\[
 G_{n,r}=g_n+\cdots+g_{n+r-1}=p_{n+r}-p_n .
\]
For $1\le H<N$ choose $r$ uniformly from $1,\ldots,H$ and then $n$ uniformly from $1,\ldots,N-r$. Writing $\ee(t)=\exp(2\pi i t)$, the Fourier transform of $G_{n,r}$ is
\begin{equation}\label{eq:mean}
 \M(\theta)=\frac1H\sum_{r=1}^H F_r(\theta),\qquad
 F_r(\theta)=\frac{1}{N-r}\sum_{n=1}^{N-r}\ee(\theta G_{n,r}).
\end{equation}
In particular, if $P$ is the probability that $6\mid G_{n,r}$, then
\begin{equation}\label{eq:six}
 \real\M(1/6)=P-\tfrac12(1-P)=\tfrac12(3P-1),
\end{equation}
since the cosine is $-1/2$ on the other two possible residues.

Wolf~\cite{wolf} studied the oscillation of period six in the distribution of individual gaps. At a fixed separation $r$, Lemke Oliver and Soundararajan~\cite[Conjecture 1.4]{los} predict a bias in the joint distribution of the two residues. Freiberg~\cite[Theorem 2.3]{freiberg} gives conditional estimates for the distance to the $r$th subsequent prime at thresholds of order at most $\log X$. Here the number of separations in the average tends to infinity.

A different average occurs in the diffraction of the primes studied by Torquato, Zhang and de Courcy-Ireland~\cite[Proposition 1]{torquato}. Expanding the square gives
\begin{equation}\label{eq:all}
 \left|\sum_{n=1}^N\ee(\theta p_n)\right|^2
   =N+2\sum_{r=1}^{N-1}(N-r)\real F_r(\theta).
\end{equation}
For fixed coprime $a,q$ the left side divided by $N^2$ tends to $\mu(q)^2/\varphi(q)^2$, by averaging $\ee(ab/q)$ over the reduced residue classes $b$. In~\eqref{eq:mean} the first $H$ separations have equal weight and the others have weight zero. Theorem~\ref{thm:main} shows that the same factor occurs throughout a neighborhood of $a/q$ even when $H/N\to0$.

Put $L=\log X$. A sum of $H$ gaps typically has size $HL$, so changing the frequency by $1/(HL)$ changes its phase by about one turn. On this scale the shorter sums give the function
\[
 \Psi(u)=\int_0^1\ee(ut)\,dt
 =\exp(\pi i u)\frac{\sin(\pi u)}{\pi u},\qquad \Psi(0)=1 .
\]

\begin{theorem}\label{thm:main}
Fix $1/6<\beta<1$, $0<c<1$, $A>0$ and $D,E\ge0$. For $X^\beta\le H\le(1-c)N$, uniformly in reduced fractions $a/q$ with $q\le L^E$ and in $|u|\le L^D$,
\begin{equation}\label{eq:copy}
 \M\left(\frac aq+\frac{u}{HL}\right)
 =\frac{\mu(q)^2}{\varphi(q)^2}\M\left(\frac{u}{HL}\right)
       +O_{\beta,c,A,D,E}(L^{-A}).
\end{equation}
For each fixed $U>0$, uniformly in the same $H,a/q$ and in $|u|\le U$,
\begin{equation}\label{eq:sinc}
 \M\left(\frac aq+\frac{u}{HL}\right)
 =\frac{\mu(q)^2}{\varphi(q)^2}\Psi(u)+O_{\beta,c,U,E}(L^{-1}).
\end{equation}
\end{theorem}

At $1/6$ the multiplier is $1/4$. Since $\M(0)=1$, equations~\eqref{eq:six} and~\eqref{eq:copy} give $P=1/2+O_{\beta,c,A}(L^{-A})$ for every fixed $A>0$. At $1/4$ the multiplier vanishes and~\eqref{eq:copy} bounds the transform throughout the indicated neighborhood. The stronger error estimate in~\eqref{eq:copy} comes from retaining the actual profile near zero, which accounts for the variation of the mean spacing across the interval.

The converse asks how far a frequency with a large transform can lie from a rational with small denominator. Distances between frequencies are taken modulo one.

\begin{theorem}\label{thm:loc}
Fix $1/3<\beta<1$, $0<c<1$ and $A>0$. Suppose $X^\beta\le H\le(1-c)N$. For all sufficiently large $X$, if $|\M(\theta)|\ge L^{-A}$, then
\begin{equation}\label{eq:loc}
 \theta=\frac aq+\frac{u}{HL}\pmod1,\qquad
 (a,q)=1,\qquad q\ \text{squarefree},\qquad
 \varphi(q)^2(1+|u|)\ll_c L^A .
\end{equation}
If $|\M(\theta)|\ge\tau$ for fixed $\tau>0$, the last bound improves to $O_c(1/\tau)$.
\end{theorem}

For a fixed threshold only finitely many centers are possible, since $\varphi(q)\to\infty$. In particular $\M(\theta)\to0$ at each fixed irrational $\theta$. On the other hand, an irrational frequency that approaches $1/6$ within $o(1/(HL))$ gives the limit $1/4$ by Theorem~\ref{thm:main}.

Both theorems are unconditional. Koukoulopoulos~\cite[Theorem 1.1]{kouk} estimates primes in arithmetic progressions in almost all short intervals. Matom\"aki, Radziwi\l\l, Shao, Tao and Ter\"av\"ainen~\cite[Corollary 1.2(ii)]{mrt} give a rational approximation when a short exponential sum over primes is large on sufficiently many intervals. The intervals in both estimates have prescribed length. The new step here is to control both endpoints of a block containing a prescribed number of primes. The proof in Section~\ref{sec:primeproof} integrates the short sums between these endpoints and bounds the total error by counting how often the intervals overlap. This gives the uniform comparison~\eqref{eq:copy} and, in the converse, the joint bound on the denominator and displacement in~\eqref{eq:loc}.

For twins, let the positions be the smaller primes of the pairs. If $p>3$ and both $p$ and $p+2$ are prime, then $p\equiv5\bmod 6$. All distances between such starts are multiples of six, so $\M(1/6)=1$ for any list of at least two starts and any $1\le H<N$. Modulo five there are three permitted classes. The height of the peak at $1/5$ depends on the proportions in these three classes.

Let $\HH$ be a finite set of $k$ integers with minimum zero and maximum $D$. A start of $\HH$ is an integer $x$ for which each $x+b$, $b\in\HH$, is prime. Other primes may lie between them. Assume $\HH$ is admissible, that is, $\nu_p=|\HH\bmod p|<p$ for each prime $p$. Put
\[
 S=\ct(\HH)=\prod_p\frac{1-\nu_p/p}{(1-1/p)^k},\quad
 \lambda_X=\frac{S}{L^k},\quad
 \UU=\{b\bmod q:(b+h,q)=1\ \text{for all }h\in\HH\}.
\]
The factors for $p>D$ are $1+O_k(p^{-2})$, so $S>0$. Write $m_q=|\UU|$. At a reduced fraction $a/q$ put
\begin{equation}\label{eq:mask}
 \B(a/q)=\frac1{m_q}\sum_{b\in\UU}\ee(ab/q),\qquad
 \R(a/q)=|\B(a/q)|^2 .
\end{equation}
Set $\B(\theta)=\R(\theta)=0$ for irrational $\theta$. The sums in~\eqref{eq:mask} occur in the sieve of Green and Tao~\cite[Section 7]{green}. For twins they give different heights at $1/5$ and $2/5$.

Write $x_1<\cdots<x_N$ for the starts in $(X,2X]$. Use $G_{i,r}=x_{i+r}-x_i$ in~\eqref{eq:mean} and denote the resulting transform by $M_{X,H}^{\HH}$. Let $P_X(d)$ count pairs $i<j$ with $x_j-x_i=d$. For $d>D$ the two copies of the pattern are disjoint. Put
\begin{equation}\label{eq:arith}
 f(d)=\frac{\ct(\HH\cup(\HH+d))}{S^2}\qquad(d>D).
\end{equation}
The union may be inadmissible, in which case its singular series is zero.

\begin{theorem}\label{thm:transfer}
Suppose that $N\sim X\lambda_X$ and that for every fixed $C>0$,
\begin{equation}\label{eq:trhyp}
 \sum_{D<d\le C/\lambda_X}|P_X(d)-X\lambda_X^2 f(d)|=o_C(X\lambda_X).
\end{equation}
For every fixed real $\theta$ and every sequence of integers $H\to\infty$ with $H<N$,
\begin{equation}\label{eq:transfer}
 M_{X,H}^{\HH}\left(\theta+\frac{u\lambda_X}{H}\right)
   =\R(\theta)\Psi(u)+o(1)
\end{equation}
uniformly for $u$ in compact sets.
\end{theorem}

The first hypothesis is the prime tuple prediction of Hardy and Littlewood~\cite{hl}. The second concerns pairs separated by at most a fixed multiple of the conjectured mean spacing. Both are open for twins. Neither hypothesis specifies the residue classes of the starts.

Kowalski~\cite[Theorem 1.3 and Proposition 5.2]{kowalski} proves a Poisson law for counts in spatial intervals under a uniform Bateman and Horn hypothesis and gives the mean of the singular series for two translates. For~\eqref{eq:transfer} the first two moments suffice to control the residue counts. The proof holds the expected number of starts in a spatial interval fixed as $X\to\infty$, then lets that number tend to infinity. This order of limits allows $H$ to grow arbitrarily slowly. The argument keeps $\theta$ fixed, leaving the converse for moving frequencies open.

Section~\ref{sec:arith} shows that $f$ is a mean-square limit of periodic functions of the distance between starts. Its nonzero frequencies have unbounded squarefree denominators. Section~\ref{sec:period} considers the related question of almost periodicity in the starting index when the number of gaps is fixed.

\section{Sums over a prescribed number of primes}\label{sec:primeproof}

The estimate for $F_r$ comes from integrating a short interval sum from $p_n$ to $p_{n+r}$. A prime well inside this interval is counted for a length $h$ of integration. Dividing by $h$ gives it weight one. The error from either end is small when $h$ is small compared with $H$, and the same bound will hold for all $r\le H$ starting at $p_n$.

Put $k_n=\min(H,N-n)$, $z_j=\ee(ap_j/q)$, $\lambda=\mu(q)/\varphi(q)$ and
\[
 W_{n,r}=\sum_{j=1}^r\log p_{n+j}.
\]
Here $\lambda$ is the mean of $\ee(ab/q)$ over the reduced classes modulo $q$, by the Ramanujan sum identity.

\begin{lemma}\label{lem:pr}
In the range of Theorem~\ref{thm:main} there are numbers $T_n\ge0$ such that for $1\le r\le k_n$,
\begin{equation}\label{eq:control}
 |G_{n,r}-W_{n,r}|+
 \left|\sum_{j=1}^r(z_{n+j}-\lambda)\log p_{n+j}\right|\ll T_n.
\end{equation}
For every fixed $J>0$,
\begin{equation}\label{eq:overlap}
 \frac1{NH}\sum_{n<N}T_n\ll_{\beta,E,J}L^{-J},\qquad
 \max_{k\le N}\left|\sum_{n\le k}(z_n-\lambda)\right|
 \ll_{\beta,E,J}NL^{-J}.
\end{equation}
\end{lemma}

\begin{proof}
Take $h=X^\gamma$ with $1/6<\gamma<\beta$. For $d=1,q$ write
\[
 E_d(t)=\max_{(b,d)=1}\left|
 \sum_{\substack{t<p\le t+h\\p\equiv b\bmod d}}\log p-\frac h{\varphi(d)}\right|.
\]
By Koukoulopoulos~\cite[Theorem 1.1 and the paragraph following it]{kouk}, for every fixed $B>0$,
\begin{equation}\label{eq:short}
 \int_X^{2X}(E_1(t)+E_q(t))\,dt\ll_{\gamma,B,E}hXL^{-B}.
\end{equation}
Indeed $q\le L^E$ implies $q^2\le h/X^{1/6+\eta}$ for some $\eta>0$ and all sufficiently large $X$. Set
\[
 T_n=hL+\frac1h\int_{p_n}^{p_{n+k_n}}(E_1(t)+qE_q(t))\,dt.
\]

Integrate the prime sum for $d=1$ over $p_n<t\le p_{n+r}$ and divide by $h$. The main term is $G_{n,r}$. The weighted sum differs from $W_{n,r}$ by $O(hL)$, since only primes within $h$ to the right of either endpoint can have the wrong weight. For $d=q$ multiply the sum in class $b$ by $\ee(ab/q)-\lambda$ and add over the reduced classes. The main terms cancel, the error is at most $2qE_q(t)$, and all primes in the sum exceed $q$. The same integration proves~\eqref{eq:control}.

Each $t$ belongs to at most $H$ of the intervals of integration, apart from endpoints. Since $N\sim X/L$, equation~\eqref{eq:short} gives
\[
 \frac1{NH}\sum_{n<N}T_n\ll \frac{hL}{H}+L^{1+E-B}.
\]
Integration over $(X,p_k]$ instead gives
\[
 \max_{k\le N}\left|\sum_{n\le k}(z_n-\lambda)\log p_n\right|
 \ll hL+XL^{E-B}.
\]
Partial summation with $1/\log p_n$ gives the second estimate of~\eqref{eq:overlap}. For both estimates take $\gamma=(\beta+1/6)/2$ and $B>E+J+2$. The bounds also hold with any fixed $\gamma$ in the indicated range if the constants may depend on $\gamma$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
At $\theta=a/q+u/(HL)$ each summand in~\eqref{eq:mean} is
\[
 \overline z_n z_{n+r}\,\ee(uG_{n,r}/(HL)).
\]
First replace the last factor by $w_{n,r}=\ee(uW_{n,r}/(HL))$. By~\eqref{eq:control} the cost in the average, with or without the factors $\overline z_n z_{n+r}$, is
\[
 \ll_c\frac{|u|}{HLN}\sum_{n<N}T_n\ll L^{-A},
\]
where $J>A+D+2$ in~\eqref{eq:overlap}. For fixed $r$ the new sum increases with $n$, since $W_{n+1,r}-W_{n,r}=\log(p_{n+r+1}/p_{n+1})>0$.

For fixed $n$ the supremum plus total variation of $w_{n,r}/((N-r)\log p_{n+r})$ over $1\le r\le k_n$ is $O_c((1+|u|)/(NL))$. Indeed $W_{n,r}$ increases by at most $H\log(2X)$ and the other two factors are monotone. Partial summation using~\eqref{eq:control} gives
\[
 \left|\sum_{r=1}^{k_n}\frac{(z_{n+r}-\lambda)w_{n,r}}{N-r}\right|
 \ll_c\frac{(1+|u|)T_n}{NL}.
\]
Multiply by $\overline z_n/H$ and sum over $n$. By~\eqref{eq:overlap} this replaces $z_{n+r}$ by $\lambda$ at a cost $O(L^{-A})$.

For fixed $r$, all $W_{n,r}$ lie between $rL$ and $r(L+\log 2)$. Hence the variation of $w_{n,r}$ in $n$ is $O(|u|/L)$. Partial summation with the second estimate of~\eqref{eq:overlap} replaces $\overline z_n$ by $\lambda$ with the same saving. Thus
\begin{equation}\label{eq:retain}
 \M\left(\frac aq+\frac{u}{HL}\right)
 =\frac{\lambda^2}{H}\sum_{n<N}\sum_{r=1}^{k_n}
       \frac{w_{n,r}}{N-r}+O(L^{-A}).
\end{equation}
Replacing $W_{n,r}$ by $G_{n,r}$ again proves~\eqref{eq:copy}.

For $|u|\le U$ the same bounds on $W_{n,r}$ give $w_{n,r}=\ee(ur/H)+O_U(1/L)$. For each $r$ the $N-r$ terms cancel the denominator in~\eqref{eq:retain}, leaving
\[
 \frac{\lambda^2}{H}\sum_{r=1}^H\ee(ur/H)
   =\lambda^2\Psi(u)+O_U(1/H).
\]
Taking $A=2$ and $D=1$ in~\eqref{eq:retain} proves~\eqref{eq:sinc}.
\end{proof}

\section{The location of large values}\label{sec:loc}

The short interval estimate used below first gives a rational approximation on the scale $1/h$, where $h$ is smaller than $H$. Integration between prime endpoints improves this to the scale $1/(HL)$. A final summation retains the dependence on the denominator.

\begin{proof}[Proof of Theorem~\ref{thm:loc}]
Put $\gamma=(\beta+1/3)/2$ and $h=X^\gamma$. In Corollary 1.2(ii) of Matom\"aki et al.~\cite{mrt} take $0<\varepsilon<\min(\gamma-1/3,1-\gamma)$ and the polynomial $P_t(n)=\theta n$. For $B>A+4$ the result gives the following alternative. Either there is a reduced fraction $a/q$ with
\begin{equation}\label{eq:prelim}
 \theta=a/q+\delta\pmod1,\qquad q\le L^E,\qquad |\delta|\le L^E/h
\end{equation}
for some fixed $E$ depending on $B,\gamma$, or the sums of $\Lambda(n)\ee(\theta n)$ over $(t,t+h]$ are $O(hL^{-B})$ outside a set of $t\in[X,2X]$ of measure $O(XL^{-B})$. Here $\Lambda$ is the von Mangoldt function. The coefficient of $n$ in $P_t(t+n)$ is independent of $t$, so the alternative holds also for $\theta$ depending on $X$.

Suppose first that~\eqref{eq:prelim} fails. Write
\[
 J(t)=\left|\sum_{t<p\le t+h}\ee(\theta p)\log p\right|,\qquad
 D_n=\max_{k\le k_n}\left|\sum_{j=1}^k\ee(\theta p_{n+j})\log p_{n+j}\right|.
\]
The exceptional set contributes $O(XhL^{1-B})$ to the integral of $J$, using the trivial bound $O(hL)$. Removing higher prime powers costs $O(h\sqrt X L^2)$, since each occurs for a length at most $h$. Integration as in Lemma~\ref{lem:pr} gives
\[
 D_n\ll hL+\frac1h\int_{p_n}^{p_{n+k_n}}J(t)\,dt,\qquad
 \frac1{NH}\sum_{n<N}D_n\ll hL/H+L^{2-B}.
\]
Partial summation with weights $1/((N-r)\log p_{n+r})$ gives
\begin{equation}\label{eq:outer}
 |\M(\theta)|\ll_c\frac1{NHL}\sum_{n<N}D_n.
\end{equation}
This is $o(L^{-A})$, so a frequency above the threshold must satisfy~\eqref{eq:prelim}.

Now choose $1/6<\gamma'<\gamma$ and repeat the integration with $h'=X^{\gamma'}$. In each interval $(t,t+h']$ replacing $\ee(\delta p)$ by $\ee(\delta t)$ costs $O(|\delta|h'^2L)$. The average of the remaining phase over the reduced classes is $\lambda=\mu(q)/\varphi(q)$. Thus for all $k\le k_n$,
\begin{equation}\label{eq:osc}
 \sum_{j=1}^k\ee(\theta p_{n+j})\log p_{n+j}
 =\lambda\int_{p_n}^{p_{n+k}}\ee(\delta t)\,dt+O(R_n),
\end{equation}
where $R_n=T_n(h')+|\delta|h'L\,G_{n,k_n}$ and $T_n(h')$ is the bound in Lemma~\ref{lem:pr} at length $h'$. Since $\sum_nG_{n,k_n}\le HX$ and $|\delta|h'\le L^EX^{\gamma'-\gamma}$, the mean $\sum_n R_n/(NH)$ is $O_J(L^{-J})$ for every fixed $J$.

If $\mu(q)=0$, equations~\eqref{eq:outer} and~\eqref{eq:osc} rule out a large value even when $\delta=0$. Thus $q$ is squarefree. For $\delta\ne0$ the integral in~\eqref{eq:osc} is $O(1/|\delta|)$, whence
\[
 |\M(\theta)|\ll_c\frac{|\lambda|}{HL|\delta|}+O_J(L^{-J}).
\]
In either case $|u|=HL|\delta|\ll_c L^A$. This allows the use of~\eqref{eq:retain} with $D=A+1$ and with an arbitrarily large saving $L^{-J}$.

For fixed $n$ the phase increments $\alpha_r=u\log p_{n+r+1}/(HL)$ are monotone and $|u|/H\le|\alpha_r|\le2|u|/H=o(1)$. When $|u|\ge1$, sum
\[
 w_{n,r}=\frac{w_{n,r}-w_{n,r+1}}{1-\ee(\alpha_r)}
\]
by parts up to the penultimate term. The reciprocal denominator has size and total variation $O(H/|u|)$, by integrating its derivative of size $O(|\alpha|^{-2})$. Bounding the last term separately and using the trivial bound for $|u|<1$ gives $O(H/(1+|u|))$ for every partial sum of $w_{n,r}$. Partial summation against $1/(N-r)$ in~\eqref{eq:retain} now gives
\[
 |\M(\theta)|\ll_c\frac{1}{\varphi(q)^2(1+|u|)}+O_J(L^{-J}).
\]
Taking $J>A+1$ proves both assertions.
\end{proof}

Suppose $|\M(\theta_X)|\ge\tau>0$. Since the set of possible centers is finite, there is a subsequence on which the center $a/q$ is constant. Choosing representatives with $|\theta_X-a/q|\le1/2$ and passing to a further subsequence gives $HL(\theta_X-a/q)\to u_0$. By~\eqref{eq:sinc} the limit along that subsequence is $\Psi(u_0)/\varphi(q)^2$. Since $\Psi$ vanishes at each nonzero integer, none of these integers can occur as $u_0$.

\section{Two translates of a constellation}\label{sec:arith}

Consider the starts modulo a prime $p$. Exactly $\nu_p$ residues are forbidden, namely the negatives of the residues occupied by the offsets. Each permitted class lifts to $p^{j-1}$ classes modulo $p^j$, so
\[
 m_q=\prod_{p^j\parallel q}p^{j-1}(p-\nu_p).
\]
These are the progressions used to count prime tuples, as in Kourbatov and Wolf~\cite[Section 2.1]{kw}. Every permitted class has the same number of lifts to any multiple of $q$. Thus reducing a fraction does not change the average in~\eqref{eq:mask}.

For $F(n)=\prod_{h\in\HH}(n+h)$ the amplitude $\B(a/q)$ is the normalized exponential sum in Green and Tao~\cite[(7.3) and (7.4)]{green}, up to the sign of the phase. Their Lemmas 7.1 through 7.5 give its factorization. If $p^2\mid q$, summing over the lifts at $p$ gives zero for $(a,q)=1$. For squarefree $q$, the Chinese remainder theorem gives
\begin{equation}
 R_{\mathcal H}(a/q)=\prod_{p\mid q}
 \frac{\left|\sum_{h\in\mathcal H\bmod p}\ee(-a_p h/p)\right|^2}{(p-\nu_p)^2},
 \qquad a_p\equiv a(q/p)^{-1}\pmod p . \label{eq:crt}
\end{equation}
Each occupied residue occurs once, since summing over the permitted residues amounts to subtracting the forbidden residues from a complete sum. No factor vanishes, since a polynomial of degree at most $p-1$ with coefficients zero or one vanishing at a primitive $p$th root must have all its coefficients equal, by the minimal polynomial $1+z+\cdots+z^{p-1}$. The forbidden set is nonempty and proper.

For twins and odd primes $p$ this gives $4\cos^2(2\pi a/p)/(p-2)^2$. At $1/5$ and $2/5$ the intensities are $0.04244$ and $0.29089$. For ordinary primes both are $1/16$.

There is a second way to obtain these heights. For two starts to occur at distance $d$, both $b$ and $b+d$ must be permitted modulo each $p$. The fraction of $b$ with this property, divided by the square of the permitted fraction, is
\[
 f_p(d)=\frac{1-\nu_p(\HH\cup(\HH+d))/p}{(1-\nu_p/p)^2}.
\]
For $d>D$ the product over all primes equals $f(d)$ in~\eqref{eq:arith}. Put $f(d)=0$ for $1\le d\le D$, and define $f_y(d)=\prod_{p\le y}f_p(d)$ for every integer $d$. Write
\[
 \av g=\lim_{V\to\infty}\frac1V\sum_{d=1}^V g(d),\qquad
 \|g\|_2^2=\limsup_{V\to\infty}\frac1V\sum_{d=1}^V|g(d)|^2
\]
with $\av g$ defined when the limit exists.

\begin{proposition}\label{thm:period}
For every real $\theta$ and every positive integer $q$,
\begin{equation}\label{eq:means}
 \av f=1,\qquad
 \av\big(f(d)\mathbf1_{q\mid d}\big)=1/m_q,\qquad
 \av\big(f(d)\ee(\theta d)\big)=\R(\theta).
\end{equation}
In particular the nonzero coefficients occur precisely at reduced rationals with squarefree denominator. With $t_p=\sum_{a=1}^{p-1}\R(a/p)^2$,
\begin{equation}\label{eq:period}
 \|f-f_y\|_2^2=\prod_p(1+t_p)-\prod_{p\le y}(1+t_p)
             =O_{\HH}(y^{-2}).
\end{equation}
\end{proposition}

For the first mean see also Kowalski~\cite[Proposition 5.2]{kowalski}. The finite coefficients occur in Chen~\cite[Section 2, (7)]{chen} with $M=1$ and both patterns equal to $\HH$. Formula~\eqref{eq:period} gives the mean-square error from omitting primes above $y$. For the corresponding problem for strongly multiplicative functions see Erd\H os, Kac, van Kampen and Wintner~\cite[Section 7]{ekvw}.

\begin{proof}
Each $f_p$ has mean one over a period, since averaging over $b$ and $d$ amounts to choosing $b$ and $b+d$ independently. Thus $f_y$ has mean one. For $y\ge q$, the Chinese remainder theorem gives
\[
 \av\big(f_y(d)\mathbf1_{q\mid d}\big)
 =\frac1q\prod_{p\mid q}f_p(0)
 =\frac1q\prod_{p\mid q}(1-\nu_p/p)^{-1}=\frac1{m_q}.
\]
For $U=\UU$, counting the ordered pairs in $U$ with prescribed difference gives
\[
 \prod_{p\mid q}f_p(d)=\frac{q}{m_q^2}\#\{b\in U:b+d\in U\}.
\]
The remaining factors average to one on every class modulo $q$. Multiplying by $\ee(ad/q)$ and averaging therefore gives
\[
 \frac{1}{m_q^2}\sum_{b,b'\in U}\ee(a(b'-b)/q)=\R(a/q).
\]
For irrational $\theta$ the average against $\ee(\theta d)$ vanishes by summing a geometric progression on each class modulo the period of $f_y$.

Let $\mathcal D=\mathcal H-\mathcal H$ and $y>\max(D,4k)$. The absolute logarithm of the product over $p>y$ is bounded by a constant depending on $\mathcal H$ times
\[
 \sum_{p>y}p^{-2}+
 \sum_{s\in\mathcal D}\ \sum_{\substack{p>y\\p\mid d+s}}p^{-1},
\]
since the union occupies $2k$ residues unless a collision occurs. Its average over $D<d\le V$ is $O_{\mathcal H}(1/y)$ as $V\to\infty$, by counting multiples up to $V+D$.

Both $f$ and $f_y$ have bounded fourth moments in mean uniformly in $y$. Indeed each is bounded by a fixed multiple of $\prod_{s\in\mathcal D}F(d+s)$ with $F(n)=\prod_{p\mid n}(1+K/p)$ for a suitable fixed $K$. By H\"older it suffices to bound every fixed positive integer moment of $F$. For a suitable $K_j$,
\[
 \frac1V\sum_{n\le V}F(n)^j
 \le \sum_{\ell\ge1}\frac{\mu(\ell)^2 K_j^{\omega(\ell)}}{\ell^2}<\infty ,
\]
by expanding over squarefree divisors, with $\omega$ counting distinct prime factors. The set where the absolute tail logarithm exceeds $y^{-1/2}$ has upper density $O(y^{-1/2})$. Cauchy's inequality with these fourth moments there and the relative error $O(y^{-1/2})$ elsewhere give limiting upper mean $O(y^{-1/4})$ for $|f-f_y|^2$. All the means above therefore pass to $f$ by Cauchy's inequality.

It remains to compute the mean-square error. Each $f_p$ has mean square $1+t_p$ by Parseval. For $z>y$ the additional factors in $f_z$ with $y<p\le z$ have mean one and periods coprime to the period of $f_y$. Hence
\[
 \|f_z-f_y\|_2^2=\prod_{p\le z}(1+t_p)-\prod_{p\le y}(1+t_p).
\]
Let $z\to\infty$ and use $t_p\le(p-1)k^4/(p-k)^4$ for $p>k$, by~\eqref{eq:crt}.
\end{proof}

Since $\av f=1$, a uniform relative error $o_C(1)$ in counting the admissible unions at distances $D<d\le C/\lambda_X$ suffices for~\eqref{eq:trhyp}. If the union is inadmissible, some prime at most $2k$ divides a member of every translate. Such a union contributes no pairs for large $X$.

\section{From counts of pairs to consecutive gaps}\label{app:transfer}

For Theorem~\ref{thm:transfer} fix $\theta$ and write $z_i=\ee(\theta x_i)$, $B=\B(\theta)$. In the rational case take $\theta=a/q$ in lowest terms and write $U=\UU$, $m=m_q$. For the block $x_{i+1},\ldots,x_{i+r}$ the two quantities to estimate are $x_{i+r}-x_i$ and $z_{i+1}+\cdots+z_{i+r}$. The first step is to estimate the count of starts and the sum of their phases in a moving interval of length $T/\lambda_X$, with $T$ fixed as $X\to\infty$.

\begin{lemma}\label{lem:moment}
Under the hypotheses of Theorem~\ref{thm:transfer}, take $T\ge1$ and $h=T/\lambda_X$. In $(t,t+h]$ let $Y$ count starts from the list and let $Z$ be the sum of their phases. Write $\langle g\rangle=X^{-1}\int_X^{2X}g(t)\,dt$. Then
\begin{equation}\label{eq:jm}
 J(t)=|Y-T|+|Z-BY|,\qquad
 \langle J\rangle\ll_\theta\sqrt T+o_T(1).
\end{equation}
For rational $\theta$, if $Y_b$ counts the starts in class $b\bmod q$, then
\begin{equation}\label{eq:discr}
 \left\langle\sum_{b\in U}(Y_b-Y/m)^2\right\rangle
 =T(1-1/m)+o_T(1).
\end{equation}
Here $o_T(1)$ tends to zero as $X\to\infty$ for fixed $T$ and $\theta$.
\end{lemma}

\begin{proof}
Two starts separated by $d$ belong to the same moving interval for a length $(h-d)_+$ of possible left endpoints. Restricting those endpoints to $[X,2X]$ costs $O(h^3/X)=o_T(1)$ in the second moments, since only the first $h$ integers of the sample can be affected and there are at most $O(h^2)$ pairs among them.

For $1\le d\le D$ the union of the two patterns has at least $k+1$ members. The upper bound sieve~\cite[(1.8)]{green} gives $P_X(d)\ll_{\HH} X/L^{k+1}$ for each admissible union. The contribution of these finitely many distances after multiplication by $h/X$ is $o_T(1)$.

Take $w(d)$ equal to $1$, to $\mathbf1_{q\mid d}$ in the rational case or to $\ee(\theta d)$ in the irrational case. The corresponding values of $a_w=\av(wf)$ are $1,1/m,0$ by~\eqref{eq:means}. The pair hypothesis and partial summation give
\[
 \frac2X\sum_{0<d<h}(h-d)w(d)P_X(d)
 =2\lambda_X^2\sum_{D<d<h}(h-d)w(d)f(d)+o_T(1)
 =a_wT^2+o_T(1).
\]
Indeed the total error in~\eqref{eq:trhyp} is multiplied by at most $2h/X$. Each diagonal term occurs for length $h$ up to the same boundary correction, so the diagonal contributes $Nh/X+o_T(1)=T+o_T(1)$. Taking the real part for the complex weight gives
\begin{align*}
 \langle Y\rangle&=T+o_T(1),&
 \langle Y^2\rangle&=T+T^2+o_T(1),\\
 \left\langle\sum_{b\in U}Y_b^2\right\rangle
 &=T+T^2/m+o_T(1)\quad(\theta\in\mathbb Q),&
 \langle |Z|^2\rangle&=T+o_T(1)\quad(\theta\notin\mathbb Q).
\end{align*}
In the rational case subtract $\langle Y^2\rangle/m$ to obtain~\eqref{eq:discr}. Since
\[
 Z-BY=\sum_{b\in U}\ee(ab/q)(Y_b-Y/m),
\]
Cauchy's inequality gives~\eqref{eq:jm}. In the irrational case $B=0$ and the estimate follows directly from the two second moments.
\end{proof}

\begin{lemma}\label{lem:block}
Put $A_{i,r}=\sum_{j=1}^r(z_{i+j}-B)$ and $r_i=\min(H,N-i)$. As $H\to\infty$ with $H<N$,
\begin{equation}\label{eq:trerr}
 \max_{1\le r\le H}\frac1{NH}\sum_{i\le N-r}
 \left(|\lambda_X G_{i,r}-r|+|A_{i,r}|\right)=o(1).
\end{equation}
The same bound holds if $r$ is replaced by $r_i$ and the sum is over $i<N$. Also
\begin{equation}\label{eq:prefix}
 \max_{j\le N}\left|\sum_{i\le j}(z_i-B)\right|=o(N).
\end{equation}
\end{lemma}

\begin{proof}
Let $V_i=Y(x_i)$. Integrate $Y(t)$ over $x_i<t\le x_{i+r}$ and divide by $h$. Each start in the block has weight one except possibly those within $h$ of the left endpoint. A start outside the block can contribute only if it lies within $h$ to the right of the other endpoint. Thus
\[
 \left|\frac1h\int_{x_i}^{x_{i+r}}Y(t)\,dt-r\right|\le V_i+V_{i+r}.
\]
The same estimate for $Z-BY$ and $A_{i,r}$ has an extra factor of two. Since $T/h=\lambda_X$, subtraction of the integrated constant $T$ gives
\[
 |\lambda_XG_{i,r}-r|+|A_{i,r}|
 \ll V_i+V_{i+r}+\frac1h\int_{x_i}^{x_{i+r}}J(t)\,dt.
\]

By~\eqref{eq:trhyp}, the estimate for $d\le D$ and $\av f=1$,
$\sum_i V_i=\sum_{d\le h}P_X(d)=O_T(N)$. For each $r\le H$ at most $H$ of the intervals overlap at a point, apart from endpoints. This also holds with $r_i$ in place of $r$, and the only repeated right endpoint has $V_N=0$. After summing and dividing by $NH$, each expression is bounded by
\[
 O_T(1/H)+\frac{X}{Nh}\langle J\rangle
 \ll_\theta T^{-1/2}+o_T(1)+O_T(1/H).
\]
Integrating $Z-BY$ over $(X,x_j]$ gives a bound $O(h+X\langle J\rangle/h)$ for the left side of~\eqref{eq:prefix}, counting the boundary integers trivially. Divide this bound by $N$. In each estimate, first let $X\to\infty$ and then $T\to\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
First take $H\le(1-c)N$ with $0<c<1$ fixed and $|u|\le U_0$. Write $R_X$ for the left side of~\eqref{eq:trerr}, and $R_X^*$ for its value with $r_i$ in place of $r$. Both tend to zero. Replacing $\ee(u\lambda_X G_{i,r}/H)$ by $\ee(ur/H)$ in the transform costs $O_{c,U_0}(R_X)$, since the phase error is at most $2\pi U_0|\lambda_X G_{i,r}-r|/H$.

Set $w_r=\ee(ur/H)/(N-r)$. Partial summation gives the exact identity
\[
 \sum_{r=1}^{r_i}w_r(z_{i+r}-B)
 =w_{r_i}A_{i,r_i}+\sum_{r<r_i}(w_r-w_{r+1})A_{i,r}.
\]
Since $|w_r|\ll_c1/N$ and $|w_r-w_{r+1}|\ll_{c,U_0}1/(NH)$, multiplying by $\overline z_i/H$ and summing over $i<N$ bounds the total error by $O_{c,U_0}(R_X^*+R_X)$.

This replaces $z_{i+r}$ by $B$. For each $r$ the estimate~\eqref{eq:prefix}, divided by $N-r\ge cN$, replaces the average of $\overline z_i$ by $\overline B+o(1)$. Thus
\[
 M_{X,H}^{\mathcal H}\left(\theta+\frac{u\lambda_X}{H}\right)
 =\frac{|B|^2}{H}\sum_{r=1}^H \ee(ur/H)+o(1)
 =|B|^2\int_0^1\ee(ut)\,dt+o(1),
\]
where the Riemann sum error is $O_{U_0}(1/H)$.

If $H>(1-c)N$, retain $H'=\lfloor(1-c)N\rfloor$ terms and apply the result just proved with $u'=uH'/H$. The contribution of those terms to the original average is
\[
 \frac{H'}{H}|B|^2\int_0^1\ee(u't)\,dt+o(1)
 =|B|^2\int_0^{H'/H}\ee(ut)\,dt+o(1).
\]
Each omitted term has modulus at most one. The omitted fraction and the missing part of the integral cost at most $2(1-H'/H)\le 2c+O(1/N)$ in total. Taking $X\to\infty$ and then $c\downarrow0$ proves the result for every sequence $H\to\infty$ with $H<N$.
\end{proof}

\section{Periodicity in the distance and in the index}\label{sec:period}

Let $P_{X,H}(b\bmod q)$ be the probability that the sum in~\eqref{eq:mean} is congruent to $b$. For $U_q$ the reduced residue classes, put
\[
 \pi_q(b)=\frac{\#\{v\in U_q:v+b\in U_q\}}{\varphi(q)^2}.
\]
This is the probability that two independent uniform elements of $U_q$ have difference $b$.

\begin{corollary}\label{cor:res}
In the range of Theorem~\ref{thm:main}, for fixed $q$ and every $A>0$,
\[
 P_{X,H}(b\bmod q)=\pi_q(b)+O_{q,\beta,c,A}(L^{-A}).
\]
In particular the average fraction of gap sums divisible by $q$ is $1/\varphi(q)+O_{q,\beta,c,A}(L^{-A})$.
\end{corollary}

\begin{proof}
For each $a\bmod q$ reduce $a/q$ to denominator $k=q/(a,q)$. The Fourier transform of $\pi_q$ at $a/q$ is the squared modulus of the mean of $\ee(av/q)$ over $U_q$. Reduction to $U_k$ has equal fibers, so this is $\mu(k)^2/\varphi(k)^2$. Apply~\eqref{eq:copy} at $u=0$ and invert the finite Fourier transform.
\end{proof}

Grouping the same frequencies by their reduced denominators gives the finite identity
\[
 q\pi_q(b)=\sum_{k\mid q}\frac{\mu(k)^2}{\varphi(k)^2}\,c_k(b),
 \qquad c_k(b)=\sum_{a\in U_k}\ee(ab/k).
\]
These are the terms of the Ramanujan expansion of the prime-pair singular series with periods dividing $q$. The tail beyond $y$ has mean square $\sum_{k>y}\mu(k)^2/\varphi(k)^3\to0$ by Goldston, Ziegler Hunts and Ngotiaoco~\cite[Corollary 1]{tail}. Since the other terms are orthogonal to every $q$-periodic function, $q\pi_q$ is the projection of the singular series onto the $q$-periodic functions.

For constellations, Proposition~\ref{thm:period} gives approximants of period $\prod_{p\le y}p$. No finite set of frequencies generates the support of $f$ over the integers. A finitely generated subgroup of $\mathbb R/\mathbb Z$ has finite torsion subgroup, whereas $\R(1/p)>0$ for every prime $p$.

In the index $i$, Bohr almost periodicity of $v_i$ means that for every $\varepsilon>0$ the shifts $s$ with $\sup_i|v_{i+s}-v_i|<\varepsilon$ have bounded gaps. For $q$th roots of unity a sufficiently small $\varepsilon$ forces an exact period.

\begin{proposition}\label{prop:bohr}
Fix $r\ge1$ and $(a,q)=1$. For ordinary primes the sequence $\ee(aG_{i,r}/q)$ is Bohr almost periodic on a tail if and only if $q=1$ or $2$. For starts of $\HH$ under the assumptions of Theorem~\ref{thm:transfer}, the corresponding criterion is $m_q=1$.
\end{proposition}

\begin{proof}
If there is only one permitted class the phase is eventually one. This includes the primes for $q=1,2$.

For primes and $q\ge3$, arbitrarily long runs of consecutive primes in a single residue class~\cite[Theorem 3.3]{maynard} give arbitrarily long strings of ones. A periodic tail would therefore be identically one. It would follow that the prime residues are eventually periodic with period $r$. The same runs would force the residues to be eventually constant, contrary to Dirichlet's theorem.

For a constellation with $m_q>1$, suppose the phase has period $P$ on a tail. Then $G_{i,r}$ modulo $q$ has period $P$. The sum of the $P$ increments $G_{i+jr,r}$, $0\le j<P$, repeats modulo $q$ when $i$ is shifted by $rP$. Adding $q$ successive blocks gives $x_{i+qrP}\equiv x_i\bmod q$.

Equation~\eqref{eq:prefix} at each of the $q$ frequencies modulo $q$ and Fourier inversion give proportion $1/m_q+o(1)$ for each permitted class in $(X,2X]$. A periodic sequence of residues must therefore have equal counts in a period. In every interval the discrepancy of each class from $Y/m_q$ would be bounded by twice the period, independently of the interval length. For sufficiently large fixed $T$ this contradicts~\eqref{eq:discr}.
\end{proof}

\section{Numerical comparisons}\label{sec:tests}

\subsection{Diffraction of the positions}

For a list of $N$ positions write $A(\theta)=\sum_j\ee(\theta x_j)$ and $\widehat P(\theta)=A(\theta)/N$. The structure factor $|A|^2/N$ has integral one over $[0,1]$. At a rational frequency the predicted height is $N\R(a/q)$. Such a maximum in a finite sample is called a Bragg peak here. Its growth need not imply a point mass in the limiting diffraction measure. For ordinary primes the measures $|A|^2\,d\theta/N$ converge weakly to $d\theta$ by Humeniuk, Ramsey and Strungaru~\cite[Theorem 5.13]{hrs}. Appendix~\ref{sec:weak} treats the distinction between starts and members of a constellation.

\begin{figure}[!htbp]
\centering
\includegraphics[width=1\linewidth]{exp02_diffraction.png}
\caption{Structure factors for primes, twins, triplets $\{0,2,6\}$ and pairs $\{0,6\}$ with starts in $[10^9,10^9+46\,126\,080)$. The four samples contain $2\,223\,672$, $141\,452$, $14\,809$ and $282\,385$ starts. Circles give measurements at selected rationals and horizontal marks give the predictions from~\eqref{eq:mask}.}\label{fig:1}
\end{figure}

In Figure~\ref{fig:1} the peak at $1/6$ has height $141\,452$ for twin starts. The prediction for the primes is $2\,223\,672/4=555\,918$. Dividing each height by the number of points in its sample gives $1$ and $1/4$. Figure~\ref{fig:2} compares the resulting intensities $|\widehat P(a/q)|^2$ with~\eqref{eq:mask} for eight patterns, requiring all their primes to lie in $(10^5,10^9]$.

\begin{figure}[!htbp]
\centering
\includegraphics[width=0.75\linewidth]{exp01b_formfactor.png}
\caption{Measured and predicted intensities for eight patterns. Of the $2\,448$ entries with $3\le q\le31$, the plot shows the $1\,680$ for which the prediction exceeds $10^{-6}$. The line is the diagonal.}\label{fig:2}
\end{figure}

For twins the measured intensities at $1/5$ and $2/5$ are $0.04252$ and $0.29082$. The predictions are $0.04244$ and $0.29089$. These measurements use all distances with the weights in~\eqref{eq:all}. The comparison with the first 128 separations appears in Section~\ref{sec:profile}.

\subsection{The order of the gaps}

Deleting the zeros from the list of prime gaps modulo six leaves alternating entries $2,4$ or $4,2$. Each nonzero entry switches the prime residue between $1$ and $5$, and the direction of the switch determines the entry. It follows that the sum of two consecutive gaps is divisible by six exactly when both gaps switch the residue or both leave it unchanged.

In a uniform permutation of the gaps the expected proportion of adjacent sums divisible by six is
\begin{equation}\label{eq:shuffle}
 \frac{m_0(m_0-1)+2m_2m_4}{m(m-1)},
\end{equation}
where $m_b$ counts gaps congruent to $b$ and $m$ is the total number of gaps. This counts ordered choices of two distinct positions with residues $(0,0)$, $(2,4)$ or $(4,2)$.

Among the $606\,027$ gaps between primes in $(10^7,2\cdot10^7]$, the counts are $m_0=264556$, $m_2=170736$ and $m_4=170735$. The fraction divisible by six is $0.43654$ for single gaps and $0.48945$ for sums of two consecutive gaps. After one random permutation the latter fraction falls to $0.34955$, close to the prediction $0.34931$ from~\eqref{eq:shuffle}. The permutation preserves the frequency of each gap length but destroys the alternation of the nonzero residues.

\subsection{The averaged transform for primes and twins}\label{sec:profile}

For $X=10^7$ and $H=512$, each of the $H$ histograms of distances $G_{n,r}$ has total count $N-r$. Dividing each histogram by $N-r$ and averaging gives the distribution whose Fourier transform is~\eqref{eq:mean}. Figure~\ref{fig:3} shows the modulus of this transform.

\begin{figure}[!htbp]
\centering
\includegraphics[width=1\linewidth]{profile.pdf}
\caption{The modulus of $\M$ near $1/6$ and $1/4$. The dashed curve is $|\Psi(u)|/4$. The two curves near zero are the original order at $1/4$ and the permutation at $1/6$.}\label{fig:3}
\end{figure}

At the two centers the measured values are $|\M(1/6)|=0.249525$ and $|\M(1/4)|=0.000610$. The permutation gives $0.000269$ at $1/6$. In the original order the proportion of sums divisible by six is $0.49968362$. Substituting in~\eqref{eq:six} gives $\real\M(1/6)\simeq0.249525$.

For the $141\,452$ twin starts in Figure~\ref{fig:1}, the average over the first $H=128$ separations gives moduli $0.04198$ at $1/5$ and $0.29062$ at $2/5$. The corresponding predictions from~\eqref{eq:mask} are $0.04244$ and $0.29089$. The sample interval has length about $0.046X$, so this comparison extends the conditional prediction of Theorem~\ref{thm:transfer} to a shorter interval than the one in its statement.

\subsection{Individual separations}

For a fixed $q\ge3$ put $P_r(q)$ equal to the fraction of gap sums of length $r$ divisible by $q$ and $\rho_r=(\varphi(q)P_r(q)-1)/(\varphi(q)-1)$. Lemke Oliver and Soundararajan~\cite[Conjecture 1.4]{los} predict, for fixed $r\ge2$,
\begin{equation}
 \rho_r=-\frac{1}{2(r-1)\log X}+o(1/\log X). \label{eq:los}
\end{equation}
This form follows by summing the diagonal endpoint probabilities and subtracting the counts at $X$ from those at $2X$. Omitting the final $r$ starting primes changes the average by $O(r/N)$. The adjacent case $r=1$ has a separate correction of order $\log\log X/\log X$.

The estimate in Corollary~\ref{cor:res} is consistent with such a bias. A contribution at any fixed length receives weight $1/H$, which is smaller than any fixed inverse power of $L$ in the range of Theorem~\ref{thm:main}.

Table~\ref{tab:1} compares $r=2$ with the mean over $20\le r\le400$ in the intervals $[10^9,2\cdot10^9)$ and $[10^{12},10^{12}+10^9)$, containing $47\,374\,753$ and $36\,190\,991$ primes respectively. For each sample let $\bar L$ be the mean of $\log p$ over its primes and put
\[
 C_2(q)=-2\bar L\rho_2,\qquad
 T(q)=-\frac{1}{381}\sum_{r=20}^{400}2\bar L r\,\rho_r .
\]
The first quantity tests the coefficient at lag two. Substitution of~\eqref{eq:los} gives reference values of $1$ and $1.00806$ respectively. Replacing $r-1$ by $r$ gives $0.5$ and $1$. Thus the two predictions differ by a factor of two at lag two and by less than one percent in the average.

\begin{table}[!htbp]
\centering
\caption{Normalized return deficits at lag two and across lags 20 to 400.}\label{tab:1}\smallskip
\begin{tabular}{@{}crrrr@{}}
\toprule
 & \multicolumn{2}{c}{$C_2(q)$} & \multicolumn{2}{c}{$T(q)$}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
$q$ & Near $10^9$ & Near $10^{12}$ & Near $10^9$ & Near $10^{12}$\\
\midrule
3 & 0.739 & 0.728 & 1.041 & 0.919\\
5 & 0.748 & 0.739 & 1.028 & 1.047\\
7 & 0.897 & 0.876 & 0.943 & 1.007\\
11 & 1.093 & 1.074 & 1.057 & 1.049\\
13 & 1.056 & 1.038 & 1.041 & 1.006\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:1} gives the five odd prime moduli in the experiment. Since all gaps here are even, the row for $q=3$ also gives the values for $q=6$. The dependence on $q$ at lag two remains visible in the second sample. This interval has relative length $10^{-3}$, so comparison with the dyadic prediction is exploratory. The samples do not provide an error estimate for~\eqref{eq:los}.

\subsection{Phase recovery in the eight samples}

A pattern and its reflection have the same intensities. The phase test based on Proposition~\ref{thm:inverse} uses $T_{29}=\widehat P(1/29)^2\overline{\widehat P(2/29)}$. For each sample the test selects the pattern whose predicted value lies closest to the measured value among the 28 admissible subsets of $[0,12]$ containing zero. The smallest distance between predictions was $2.63\cdot10^{-6}$.

For the reflected triplets $\{0,2,6\}$ and $\{0,4,6\}$ the predicted imaginary parts of $T_{29}$ are $+6.59$ and $-6.59$ in units of $10^{-5}$. The measured values are $+6.31$ and $-5.90$. The test recovered seven of the eight patterns. For the $3\,623$ starts of $\{0,2,6,8,12\}$ the nearest value belonged to $\{0,2,8,12\}$. Proposition~\ref{thm:inverse} proves uniqueness with exact data. A measurement error below half the minimum separation suffices for this finite list, and no such accuracy is assumed here.

\section{Open questions}

Can one obtain the limit in~\eqref{eq:sinc} for a fixed $a/q$ whenever $H\to\infty$ and $H<N$? For $\HH=\{0\}$, Theorem~\ref{thm:transfer} reduces this to proving~\eqref{eq:trhyp} for distances up to $C\log X$. The proof of Theorem~\ref{thm:main} avoids that assumption at the cost of a lower bound on $H$. The exponents $1/6$ and $1/3$ come from the two available short interval estimates. A second question is whether the converse holds throughout the range of Theorem~\ref{thm:main}.

For constellations, Theorem~\ref{thm:transfer} fixes the central frequency before taking a spatial mean. To locate all large values one would need to control the error as the central frequency varies with $X$. The example of irrational frequencies approaching $1/6$ in Section~\ref{sec:intro} shows why pointwise decay at irrational frequencies is insufficient.

One can ask a related question without assuming a count of prime tuples. Appendix~\ref{sec:fejer} uses a sum of squared norms to select a length $K$ between $\lfloor\sqrt H\rfloor$ and $H$ for which an aggregate lower bound holds. Does a bound with the same leading term hold at $K=H$ for every sufficiently large sample of twin starts?

\clearpage

\appendix
\section{Finite samples and the sieve bound}\label{sec:finite}

The lower bound in this appendix follows from Montgomery's uncertainty principle~\cite{mont}. The inner product in the proof of Green and Tao's Lemma 7.5~\cite{green} gives the remainder by orthogonal projection. To characterize equality it remains to check that the vectors indexed by the permitted residues are linearly independent. For squarefree $q$ write $\sum_a^*$ for the sum over reduced residues modulo $q$. Define
\[
 c(q)=\prod_{p\mid q}\frac{\nu_p}{p-\nu_p},\qquad
 C(Q)=\sum_{\substack{q\le Q\\q\ {\rm squarefree}}} c(q).
\]
The term $q=1$ contributes the single frequency zero and has $c(1)=1$. Extend $c$ by zero off the squarefree integers.

\begin{proposition}[Finite samples]\label{thm:finite}
Let $P$ be any probability distribution supported on the permitted classes modulo a squarefree $q$. Write $\widehat P(a/q)$ for its mean phase. Then
\begin{equation}
 \sum_a^*|\widehat P(a/q)|^2
 =c(q)+\sum_a^*|\widehat P(a/q)-B_{\mathcal H}(a/q)|^2 . \label{eq:excess}
\end{equation}
Equality with $c(q)$ alone holds exactly for the uniform distribution. In particular, the total normalized intensity of any nonempty sample of constellation starts greater than $Q$, summed over reduced fractions of denominator at most $Q$, is at least $C(Q)$.
\end{proposition}

\begin{proof}
Write $v(x)=(\ee(ax/q))_a^*$ and $b=(B_{\mathcal H}(a/q))_a^*$. For a permitted $x$ modulo $p$, the sum $\sum_{a=1}^{p-1}\ee(a(x-y)/p)$ equals $p-1$ for $y=x$ and $-1$ otherwise. Its average over permitted $y$ is $p/(p-\nu_p)-1$. The Chinese remainder theorem therefore gives
\[
 \langle v(x),b\rangle=c(q)=\|b\|^2
\]
for every permitted $x$, the second equality following by averaging over $x$. Averaging instead with $P$ proves~\eqref{eq:excess} by orthogonality.

For uniqueness, at each prime the Gram matrix of these vectors on the permitted classes is $pI-\mathbf1\mathbf1^*$. Its least eigenvalue is $\nu_p>0$. The matrix at $q$ is their tensor product up to permutation, so the permitted vectors are independent. Thus only the uniform weights give $b$. In fact the remainder is at least $(\prod_{p\mid q}\nu_p)\sum_{x\in U_{\mathcal H}(q)}|P(x)-1/m_q|^2$. Every start greater than $Q$ avoids all the forbidden classes for $p\le Q$. Summing and retaining the nonnegative contributions from other denominators proves the last assertion.
\end{proof}

For example, among twin starts above five the four primitive intensities modulo five have sum at least $2/3$. At the minimum they split into two pairs of unequal heights as in~\eqref{eq:crt}. Excess intensity measures the deviation from uniformity, with no independence assumption on the starts.

Applying Tao's uncertainty principle for groups of prime order~\cite[Theorem 1.1]{uncertainty} successively at the prime divisors of $q$ gives the following count.

\begin{corollary}[Support at a fixed denominator]\label{thm:support}
For every fixed squarefree $q>1$ put $s(q)=\prod_{p\mid q}\nu_p$. There exists $\eta(\mathcal H,q)>0$ such that for every probability distribution $P$ on the permitted classes at least $s(q)$ of the primitive intensities $|\widehat P(a/q)|^2$ are at least $\eta(\mathcal H,q)$. For a finite unweighted sample of permitted starts all $\varphi(q)$ primitive intensities are nonzero.
\end{corollary}

\begin{proof}
A nonzero complex vector supported on the permitted residues modulo $p$ has at most $p-\nu_p$ nonzero coordinates. By Tao's inequality its Fourier transform has at least $\nu_p+1$ nonzero coordinates, at least $\nu_p$ of them away from zero.

For squarefree $q$ the primitive frequencies correspond to a nonzero frequency in each prime coordinate. Apply the transforms one coordinate at a time. A nonzero slice in the first coordinate gives at least $\nu_p$ distinct choices of its frequency for which the remaining array is nonzero. Each such array is supported on the remaining permitted classes. Induction gives at least $s(q)$ nonzero outputs. The $s(q)$th largest squared modulus is continuous on the compact probability simplex and strictly positive everywhere, hence has a positive minimum.

For the final assertion the empirical weights are rational. Every primitive amplitude is then a Galois conjugate of $\widehat P(1/q)$, so vanishing of one would force them all to vanish. Proposition~\ref{thm:finite} excludes this possibility.
\end{proof}

Take any sequence of nonempty samples whose least start tends to infinity. Along a subsequence all their normalized rational intensities converge by diagonal selection. In every such limit, at least $s(q)$ frequencies of each squarefree denominator $q$ survive. For twins, for instance, this gives at least $2^j$ when $q$ is a product of $j$ distinct odd primes. The lower bound on the individual heights depends on $q$.

The argument of Section~\ref{sec:period} about finite generation therefore applies also to these subsequential limits.

\begin{proposition}\label{prop:mass}
As $Q\to\infty$ the bound in Proposition~\ref{thm:finite} has the expansion
\begin{equation}
 C(Q)=\frac{(\log Q)^k}{k!\,S}
       +O_{\mathcal H}\big((1+\log Q)^{k-1}\big). \label{eq:mass}
\end{equation}
\end{proposition}

\begin{proof}
Goldston, Graham, Pintz and Y\i ld\i r\i m~\cite[Lemmas 4 and 8]{ggpy} give this sieve sum with the same error order. For fixed $\mathcal H$ the following direct argument suffices. For $\Re s>0$ the Dirichlet series of $c$ is $\zeta(1+s)^k G(s)$, where
\[
 G(s)=\prod_p (1+c(p)p^{-s})(1-p^{-1-s})^k .
\]
Since $c(p)=k/p+O_{\mathcal H}(p^{-2})$ for large $p$, expansion gives an absolutely convergent coefficient series for $\Re s>-1/2$, and $G(0)=1/S$. For the ordered $k$-fold divisor function $d_k$, summing $d_k(n)/n$ up to $Y$ gives $(\log Y)^k/k!+O_k((1+\log Y)^{k-1})$. Indeed the case $k=1$ is the harmonic sum, and each induction step sums the preceding estimate at $Y/j$ with weight $1/j$, using integral comparison. Convolving with the coefficients of $G$ proves~\eqref{eq:mass}, since their absolute logarithmic moments are finite.
\end{proof}

At the uniform weights the sum at denominator $q$ is exactly $c(q)$ by~\eqref{eq:excess}. Thus the growth in~\eqref{eq:mass} is the cumulative intensity in the arithmetic model. It is also a lower bound, with the indicated remainder, for any sample whose starts are greater than $Q$.

A shorter argument already gives nonvanishing for prime denominators. Since $0\in\mathcal H$, a permitted distribution modulo $p$ is supported away from zero. Summing the geometric progression at each permitted residue gives
\[
 \sum_{a=1}^{p-1}\widehat P(a/p)=-1 .
\]
At least one primitive amplitude therefore has modulus at least $1/(p-1)$, a bound which survives passage to a limit at fixed $p$. Corollary~\ref{thm:support} strengthens this to a count of frequencies for each squarefree denominator.

Even a sample consisting of one start has nonzero intensity at every frequency. Their presence alone therefore gives little information about the order of the gaps. The next argument uses the successive positions in the list and bounds a sum of the transforms in~\eqref{eq:mean}.

\section{Finite bounds for averages of consecutive gaps}\label{sec:fejer}

Proposition~\ref{thm:finite} bounds the intensity of the positions. To obtain a bound for the first $H$ separations, the proof below sums squared norms over sliding windows and expresses the resulting weights as a mixture of uniform averages. At least one of these averages has bounded total loss.

\begin{proposition}[A finite bound for consecutive gaps]\label{thm:lag}
Let $1\le H<N$ and $Q=\lfloor\sqrt H\rfloor$. For any $N$ distinct constellation starts greater than $Q$, in increasing order, there exists $\lfloor\sqrt H\rfloor\le K\le H$ such that
\begin{equation}
 \sum_{\substack{q\le Q\\q\ {\rm squarefree}}}\sum_a^* M_{X,K}(a/q)
 \ \ge\ C(Q)-O(1). \label{eq:lag}
\end{equation}
The sum is real by conjugacy. The constant is absolute.
\end{proposition}

\begin{proof}
Fix such a $q$. In the notation of Proposition~\ref{thm:finite}, extend $v(x_i)-b$ by zero outside the list. Expand the sum of squared norms of all sliding sums of $H+1$ consecutive vectors. Each diagonal occurs $H+1$ times and each pair at lag $r$ occurs $H+1-r$ times in each order. By orthogonality to $b$, this gives
\[
 \sum_{r=1}^H w_r\left(\sum_a^* F_r(a/q)-c(q)\right)
 \ge -\frac{N(H+1)}2\big(\varphi(q)-c(q)\big),\quad
 w_r=(H+1-r)(N-r).
\]
Divide by $W=\sum w_r=H(H+1)(3N-H-2)/6$ and sum over the denominators. The loss is $O(Q^2/H)$. The left side now averages the centered expression in~\eqref{eq:lag} with weights $K(w_K-w_{K+1})/W$ for $1\le K\le H$, since the coefficients telescope and $w_{H+1}=0$.

These weights are nonnegative and sum to one. Since $w_K-w_{K+1}=N+H-2K$, their mass below $\lfloor\sqrt H\rfloor$ is $O(1/H)$. Each centered expression is bounded above by $\sum_{q\le Q}\varphi(q)=O(H)$. Omitting this initial range therefore costs $O(1)$, and at least one of the remaining terms satisfies~\eqref{eq:lag}. Bounded $H$ is covered by increasing the absolute constant.
\end{proof}

By~\eqref{eq:mass} the leading term in the lower bound is $(\log H)^k/(2^k k! S)$. The estimate concerns a sum over frequencies, since individual real parts can be negative. A bound on the span of the sample allows a longer average.

\begin{corollary}\label{cor:long}
If the starts in Proposition~\ref{thm:lag} span an interval of length $V=x_N-x_1$, one may require in addition that $K\gg H\sqrt{N/V}$. In particular for all primes in $(X,2X]$ one may take $K\gg H/\sqrt{\log X}$.
\end{corollary}

\begin{proof}
Let $\mathcal F$ be the fractions in~\eqref{eq:lag} and put
\[
 A_r=\sum_{i\le N-r}\sum_{\theta\in\mathcal F}
          \ee(\theta G_{i,r}),\qquad
 U_m=\sum_{r<m}(m-r)A_r .
\]
For $m\le H$ the elementary large sieve estimate gives
\[
 -mNQ^2/2\le U_m\ll m^2 V+mNQ^2 .
\]
Indeed the sum over all sliding windows of $m$ indices of their squared Fourier sums over $\mathcal F$ is $2U_m+mN|\mathcal F|$, including windows truncated at the ends. In a window of $t$ points spanning length $d$, translate the points to $[0,d]$ and write $P$ for their exponential sum. Since distinct frequencies are separated by at least $Q^{-2}$ modulo one, comparison with the average on disjoint arcs of this length gives
\[
 \sum_{\theta\in\mathcal F}|P(\theta)|^2
 \le Q^2\int_0^1|P|^2+2\int_0^1|P'P|
 \le (Q^2+4\pi d)t
\]
by Parseval. Summing uses $\sum t=mN$, $t\le m$ and $\sum d\le mV$, since each gap occurs at most $m$ times.

For $2\le M\le H/2$ the contribution from $K<M$ before centering and division by $W$ is $\sum_{r<M} b_r A_r$, where
\[
 b_r=\frac{w_r-w_M}{N-r}=(M-r)\left(1+\frac{H+1-M}{N-r}\right).
\]
The sequence is decreasing and concave, with $b_M=0$ and $b_{M-1}\le2$. Twice summing by parts gives $b_{M-1}U_M+\sum_{2\le m<M}(b_{m-1}-2b_m+b_{m+1})U_m$. The latter coefficients are nonpositive with total absolute value at most two. Thus the discarded contribution after division by $W$ is at most $O((M^2V/N+MQ^2)/H^2)$. Centering can only decrease it. Take $M$ equal to the larger of $\lfloor\sqrt H\rfloor$ and $\lfloor H\sqrt{N/V}/4\rfloor$, using the previous proof when the first is larger. The retained weight is bounded below by an absolute constant from the explicit weights. This proves the result.
\end{proof}

\section{Recovering the pattern from its phases}\label{sec:inverse}

Homometric sets have the same difference distribution~\cite{grimm}. Reflecting the example of Mandereau et al.~\cite[Example 6.3]{mand} by $x\mapsto11-x$ gives the two sets below. For constellations, coincidences of offsets modulo small primes require a separate check.

Take the two sets
\[
 A_0=\{0,3,5,9,10,11\},\qquad A_1=\{0,2,4,5,10,11\}
\]
and multiply every element by $66$. The resulting admissible patterns are inequivalent under translation and reflection. The positive differences before scaling, with multiplicities, are in both cases
\[
 1,1,2,2,3,4,5,5,6,6,7,8,9,10,11 .
\]
For $p>11$ the reductions are injective and the squared moduli in~\eqref{eq:crt} agree by these differences. At $2,3,11$ all offsets coincide modulo $p$. At five each pattern leaves just one permitted class, and at seven the unscaled projections are both $\{0,2,3,4,5\}$. This proves equality of $R$ at every rational.

\begin{proposition}[One exact bispectrum coefficient]\label{thm:inverse}
For an odd prime $p>2D$, the single complex number
\[
 T_p(\mathcal H)=B_{\mathcal H}(1/p)^2\overline{B_{\mathcal H}(2/p)}
\]
determines any admissible pattern of diameter at most $D$ up to translation.
\end{proposition}

\begin{proof}
Translation cancels in $T_p$. Suppose two patterns give the same value. All amplitudes lie in $\mathbb Q(\zeta_p)$ with $\zeta_p=\ee(1/p)$. Applying $\zeta_p\mapsto\zeta_p^a$ gives the same identity at $a,2a$ for each $a\ne0\bmod p$. Their amplitude ratio $V(a)$ exists by~\eqref{eq:crt} and obeys
\[
 V(2a)=1/\overline{V(a)}^2 .
\]
Doubling permutes the nonzero residues. Along a cycle $\log|V(a)|$ is multiplied by $-2$ at each step, hence is zero. Now $V(2a)=V(a)^2$, so $V(1)$ has odd order $m$ dividing $2^{\operatorname{ord}_p(2)}-1$. Since the field contains a primitive $\operatorname{lcm}(m,p)$th root, its degree gives $\varphi(\operatorname{lcm}(m,p))=p-1$, forcing $m\mid p$. Thus $V(a)=\zeta_p^{ca}$ by conjugacy. Fourier inversion gives a cyclic translation of the uniform permitted sets and hence of the offset sets. The unique circular gap longer than $p/2$ determines where to cut to recover the ordinary translation class.
\end{proof}

Related results use triple correlations~\cite{jaming}, diagonal bispectra~\cite{leroux}, binary Fourier data~\cite{levinson} and separating invariants~\cite[Theorem 4.1]{dom}. Casper and Orozco~\cite[Theorems 2.8 and 3.1]{casper} use conjugacy and doubling with second-order data. In Proposition~\ref{thm:inverse} one exact complex coefficient suffices, since doubling around a cycle determines the moduli as well.

\section{The diffraction measure for starts and for all members}\label{sec:weak}

The peaks in Figures~\ref{fig:1} and~\ref{fig:2} are pointwise measurements. To examine what survives integration against a continuous function, let $x_i$ be all $N$ starts in $(X,2X]$. In the union $E_X=\bigcup_{i=1}^N(x_i+\mathcal H)$ each prime counts once. For any finite nonempty set $E$ put
\[
 d\sigma_E(\theta)=\frac1{|E|}\left|\sum_{n\in E}\ee(n\theta)\right|^2 d\theta
 \qquad(0\le\theta<1).
\]
Let $\ell$ be the least size of an admissible union $\mathcal H\cup(\mathcal H+d)$ with $d\ne0$. Such a union exists by taking $d>D$ divisible by all primes up to $2k$, and $k+1\le\ell\le2k$.

\begin{proposition}[Under a growth condition]\label{prop:weak}
If $N(\log X)^\ell/X\to\infty$, then weakly on the circle
\[
 \sigma_{\{x_i\}}\longrightarrow d\theta,\qquad
 \sigma_{E_X}\longrightarrow\frac{1}{k}
 \left|\sum_{h\in\mathcal H}\ee(h\theta)\right|^2 d\theta.
\]
\end{proposition}

\begin{proof}
The Fourier coefficient at any fixed nonzero integer $d$ of the first measure counts pairs of starts at distance $|d|$, divided by $N$. An obstructed union gives no such pairs for large $X$. Otherwise the upper bound sieve~\cite[(1.8)]{green} bounds their count by $O_{\mathcal H,d}(X/(\log X)^\ell)=o(N)$. The constant coefficient is one. Approximation by trigonometric polynomials proves weak convergence.

If members are counted with multiplicities, the sum over $E_X$ factors into the start sum times the offset sum. Coincidences require a nonzero difference of starts in the fixed finite set $\mathcal H-\mathcal H$. By the preceding bound there are $o(N)$ such pairs, so $|E_X|=kN+o(N)$. At any given difference deleting one repeated entry changes the ordered count by at most $2k$, since the multiplicity is at most $k$. Thus all normalized coefficients have the asserted limits.
\end{proof}

For primes the proposition recovers the result of Humeniuk, Ramsey and Strungaru~\cite[Theorem 5.13]{hrs}. Their Proposition 3.18 gives the density for two translates, and Corollary 5.19 and Remark 5.20 discuss twins. For twins a shift by two is obstructed modulo three, so $\ell=4$. Under the growth condition one obtains density $1+\cos(4\pi\theta)$ for all members and density one for starts. The sufficient growth condition remains open for twins.

\clearpage
\section{Computational details}\label{sec:compute}

The scripts and data for Figures~\ref{fig:1} to~\ref{fig:3} and Table~\ref{tab:1} are available in \emph{Quasiprimes}~\cite{quasiprimes}.

The script \texttt{gaps.py} sieves the integers through $2\cdot10^7$ and computes Figure~\ref{fig:3} on a grid of 401 equally spaced offsets from $-2$ to $2$. A single permutation of the gaps uses NumPy's PCG64 generator with seed 271828. The expectation in~\eqref{eq:shuffle} is independent of the seed. The script checks that the original and permuted lists have identical histograms of single gaps and verifies selected counts directly from the prime endpoints.

For the two larger intervals, the autocorrelation of the indicator of a reduced class counts endpoint pairs in that class at each lag. Summing over classes and dividing by the number of possible starting positions gives the proportion of matches. The implementation in \texttt{verify.py} splits the indicators into overlapping blocks and subtracts the matches counted twice. Direct comparisons at selected lags, including $r=2$, $400$ and $4000$, agree with the autocorrelation counts. The script \texttt{table.py} checks Table~\ref{tab:1} against the saved summaries. Since the same primes occur in many overlapping sums, these values serve as descriptive measurements.

The file \nolinkurl{exp02_diffraction.png} gives Figure~\ref{fig:1}. Its markers are at reduced fractions with denominators $3$, $5$, $7$, $9$, $11$, $13$ and $15$, all divisors of the interval length. The file \nolinkurl{exp01b_formfactor.png} gives Figure~\ref{fig:2}, which compares intensities from the archived complex amplitudes.

The script \texttt{constellations.py} checks the predicted complex amplitudes against the finite residue sums, compares the two difference multisets in Appendix~\ref{sec:inverse} and tests the phase reconstruction against all admissible candidates of diameter at most twelve. A separate sieve extends past the last possible start in Figure~\ref{fig:1} so that a pattern crossing the right endpoint is counted.

The archive contains the measured amplitudes and the model predictions for Figure~\ref{fig:2}. Recomputing the $2\,448$ model amplitudes from the permitted residues, including the predicted zeros, gives agreement with the stored predictions within $10^{-12}$. This comparison checks the model calculation. The empirical amplitudes come from the archive.

\end{document}